\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.34in,textheight=9.23in,top=.865in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,graphicx,xcolor,booktabs}
\definecolor{cross}{RGB}{21,83,167}
\definecolor{source}{RGB}{0,108,78}
\definecolor{web}{RGB}{116,46,149}
\usepackage[colorlinks,linkcolor=cross,citecolor=source,urlcolor=web,
 breaklinks=true,pdfauthor={twinheterodox},
 pdftitle={When a rational integrand costs one more variable},
 pdfsubject={Periods, geometric genus, and algebraic independence}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\bk}{\overline{\Q}}
\newcommand{\Qb}{\overline{\Q}_2}
\newcommand{\cI}{\mathcal I}
\newcommand{\cB}{\mathcal B}

\newcommand{\dR}{\mathrm{dR}}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\slie}{\mathfrak{sl}_2}
\newcommand{\im}{\operatorname{im}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\sect}[1]{\hyperref[#1]{\S\ref*{#1}}}
\newcommand{\thf}[1]{\hyperref[#1]{Theorem~\ref*{#1}}}
\newcommand{\lem}[1]{\hyperref[#1]{Lemma~\ref*{#1}}}
\newcommand{\prf}[1]{\hyperref[#1]{Proposition~\ref*{#1}}}
\begin{document}
\begin{center}
{\fontsize{16.7}{20}\selectfont\bfseries When a rational integrand costs one more variable\par}
\vspace{9pt}
{\large twinheterodox\par}
{\small Prepared with Codex\par}
\end{center}

\begin{abstract}
Can every semialgebraic integral in \(q\) variables be written
as a finite sum of integrals of rational functions in \(q\) variables
if we may also change the domains?
We require semialgebraic domains, algebraic data and absolute
convergence. We answer Rudge's question in the negative for every
\(q\ge2\). Even the square of a plane area can require three
variables with a rational integrand. For Ramanujan's \(L(\Delta,11)\)
we prove that the minimum rises from eleven variables to twelve.
For each \(q\ge2\) we find infinitely many \(q\)-variable
semialgebraic integrals algebraically independent over the field
generated by all \(q\)-variable rational integrals. We also prove
that for every \(m\) there is a volume in \(q+1\) dimensions that
no algebraic operations on \(q\)-variable semialgebraic integrals
can produce unless their integrands' graphs have total geometric
genus at least \(m\). We use OpenAI's period orbit theorem.
\end{abstract}

\section{Squaring an area}\label{intro}

Can we calculate the square of an area by integrating a rational
function over a region in the plane? For the unit disk we can.
Squaring \(\pi=\int_0^1 4\,du/(1+u^2)\) gives
\[
          \pi^2=\int_0^1\!\int_0^1
              \frac{16}{(1+u^2)(1+v^2)}\,du\,dv .
\]
We may choose both the region of integration and the rational
function. Throughout, the regions must be described by polynomial
inequalities with real algebraic coefficients and the integrals must
converge absolutely. The coefficients of the rational function must
also be algebraic. Otherwise we could just integrate the desired
answer as a constant over the unit square.

Now take the area \(\Omega\) under a different curve,
\[
  \Omega=\int_0^1 g(u)\,du,\qquad
  g(u)=\frac{2}{\sqrt{\big(u^2+(1-u)^2\big)
                            \big(2u^2+3(1-u)^2\big)}} .
\]
The region \(0\le u\le1,\ 0\le y\le g(u)\) is bounded. Squaring
the upper inequality gives a polynomial description. Multiplying the
two heights \(g(u)\) and \(g(v)\) gives a solid over the unit square.
\begin{center}
\includegraphics[width=.94\linewidth]{diagram.pdf}
\end{center}
\noindent
By Fubini the volume of this solid is \(\Omega^2\).
Can we remove the square root from the double integral by changing
the region, the integrand or both?
We prove that \emph{no rational function on any allowed plane
region} gives the same integral. Even a finite sum of such double
integrals cannot suffice.

\subsection{The question in every dimension}\label{question}

Let \(k=\bk\subset\C\) and let \(k_{\R}=k\cap\R\). All semialgebraic
sets and functions below are defined over \(k_{\R}\). Thus their
descriptions use finite Boolean combinations of polynomial equalities
and inequalities. We allow complex functions by taking real and
imaginary parts. By a rational integral we mean an integral of
a rational function, with no restriction on whether its value
is rational.

Following Rudge \cite[\S2.2]{Rudge}, write \(S_q\) for the \(k\)-span
of the absolutely convergent integrals of semialgebraic functions in
\(q\) variables over semialgebraic domains, and \(R_q\) for the
corresponding span for rational functions over \(k\). Poles on null
sets are allowed. Unbounded domains are allowed too. One can pass
to the unit cube by semialgebraic substitutions and absorb the
domain into the integrand for \(S_q\). For \(R_q\), the indicator
of the domain need not be rational. We allow a finite sum with
a different domain for each term. We put \(S_0=R_0=k\).
Padding by unit intervals and taking volumes under graphs give
\begin{equation}\label{chain}
                   S_{q-1}\subseteq R_q\subseteq S_q\subseteq R_{q+1}.
\end{equation}
For the graph construction, separate the positive and negative
parts of the real and imaginary components. The integral of each
part is the integral of \(1\) over its subgraph.

Rudge asks in the last sentence of \cite[\S14, Question~1]{Rudge}
whether \(S_q\subseteq R_q+S_{q-1}\) for \(q\ge2\).
By \eqref{chain} this asks whether \(R_q=S_q\).
Rudge notes that the inclusion is strict for \(q=1\), using an
elliptic integral. The powers of one fixed area give a negative
answer in every dimension.

\begin{theorem}\label{square}
For every \(q\ge1\),
\[
                         \Omega^q\in S_q\setminus R_q .
\]
Thus the minimum numbers of variables for \(\Omega^q\) are \(q\)
and \(q+1\) for semialgebraic and rational integrands respectively.
\end{theorem}

There is an important limitation to this example. Since \(\Omega\)
is an area, it belongs to \(R_2\). Anyone who knows all rational
double integrals can therefore obtain \(\Omega^2\) by multiplication.
What remains out of reach even if we allow arbitrary algebraic
operations on the answers?

\subsection{The field generated by the answers}\label{field}

We allow algebraic operations even after adjoining all iterated
integrals on curves of the following kind.
Let \(\cI\) consist of all finite iterated integrals of regular
algebraic one-forms on smooth affine curves over \(k\), along
piecewise \(C^1\) paths with ordinary algebraic endpoints. For
pullbacks \(h_i(t)\,dt\) this means the integral of
\(\prod_i h_i(t_i)\) over \(0<t_1<\cdots<t_r<1\).
There is no bound on \(r\). Define
\[
              E_q=\overline{k(R_q,\cI)}\ \subset\C ,
\]
where the bar denotes algebraic closure inside \(\C\).

\begin{theorem}\label{infinite}
For every \(q\ge2\) there are infinitely many positive numbers in
\(S_q\) algebraically independent over \(E_q\). They can be taken
to be volumes of compact semialgebraic sets in \(\R^{q+1}\).
\end{theorem}

In particular, even if we know all but one of the chosen volumes,
the remaining volume is transcendental over the field they generate
together with \(E_q\). Here is an explicit example of the obstruction
in dimension eleven.
Write
\[
   \Delta(z)=t\prod_{n\ge1}(1-t^n)^{24}=\sum_{n\ge1}\tau(n)t^n,
   \qquad t=e^{2\pi iz},
\]
and use the classical normalization
\(L(\Delta,s)=\sum_{n\ge1}\tau(n)n^{-s}\) in the half-plane
of convergence, continued to the critical integers.

\begin{theorem}\label{delta}
The numbers \(L(\Delta,11)\) and \(\pi L(\Delta,10)\) are
algebraically independent over \(E_{11}\).
For every \(1\le s\le11\) the number
\(\pi^{11-s}L(\Delta,s)\) belongs to \(S_{11}\) and is
transcendental over \(E_{11}\). Each requires exactly twelve
variables with a rational integrand. After multiplication by
\(\pi^r\), for any integer \(r\ge1\), the minimum is \(11+r\)
for both kinds of integrand.
\end{theorem}

\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
&\multicolumn{3}{c}{Minimum number of variables}\\
\cmidrule(lr){2-4}
Number&Semialgebraic integrand&Rational integrand&Volume\\
\midrule
\(\pi^2\)&2&2&3\\
\(\pi\Omega\)&2&2&3\\
\(\Omega^2\)&2&3&3\\
\(L(\Delta,11)\)&11&12&12\\
\(\pi L(\Delta,11)\)&12&12&13\\
\bottomrule
\end{tabular}
\end{center}
\noindent
The first two counts allow finite sums. The last requires a
single set of the indicated volume. Slicing along one coordinate
gives a semialgebraic integral in one fewer variable. Infinite
fiber lengths, if any, can be set to zero on their null set.
Conversely all five numbers have positive integral formulas,
so we can take the region under the integrand.

Why can we integrate \(\pi\Omega\) rationally in two variables
when we cannot do the same for \(\Omega^2\)? For \(D>0\),
\begin{equation}\label{absorb}
      \frac{\pi}{\sqrt D}
          =2\int_0^1\frac{dv}{(1-v)^2+Dv^2}.
\end{equation}
Indeed \(t=v/(1-v)\) gives twice the integral of
\(1/(1+Dt^2)\) from zero to infinity. Take \(D\) to be the
polynomial under the square root in \(g(u)\). Multiplying by
\(\pi\) lets us replace the square root by one rational integration.
The same identity
explains why the last two rows agree in the rational column.
The lower bounds in the first three rows follow from
\thf{many} below and those in the last two from \thf{delta}.

\subsection{What changes when the integrand is rational?}\label{road}

In \cite[Theorems~1.2 and 1.3]{DP} we proved the independence
statements of Theorems~\ref{infinite} and \ref{delta} over the field
obtained using \(S_{q-1}\) in place of \(R_q\). The old argument
counted variables. Both sides of Rudge's question use \(q\)
variables, so this count cannot distinguish them.

Instead consider the graph of the integrand. For a rational
function, projection to the independent variables has a rational
inverse on a dense open set. For \(g\) the same projection is
generically two-to-one on its algebraic curve. The area under \(g\)
is an elliptic integral. In fact, putting
\(x=u^2/(u^2+(1-u)^2)\) gives
\begin{equation}\label{elliptic}
   \Omega=\int_0^1\frac{dx}{\sqrt{x(1-x)(3-x)}} .
\end{equation}
On the curve \(y^2=x(1-x)(3-x)\) we can go from \(0\) to \(1\)
on the positive sheet and return on the negative sheet. The integral
of \(dx/y\) on this closed cycle is \(2\Omega\).

The distinction we exploit is the presence of regular differential
forms of top degree on a smooth projective model of the graph.
For rational graphs there are none. The boundary of the domain
can itself have complicated geometry, but it contributes in lower
dimension. We separate these two contributions in \sect{geometry}.
The number of independent top forms is called the \emph{geometric
genus}.

For polynomials in \(\pi\) and certain elliptic integrals,
\thf{many} gives the exact minimum total genus in the fewest
possible variables. This number can be arbitrarily large, yet
the values are easy to obtain once we can multiply areas.

What if we allow multiplication from the outset? In
\thf{collective}, for any \(m\) and fixed \(q\ge2\) we find one volume that
cannot be obtained by algebraic operations on any list of
\(q\)-variable integrals whose graphs have total genus below \(m\).
We count each birational class just once across the entire list.

All arithmetic obstructions in this paper use OpenAI's period orbit
theorem \cite[Theorem~7.3]{OA}, as in \cite[\S3]{DP}. We state the
precise input below and take it as an external result.
The linear argument in \sect{genus} proves \thf{square}.
Sections~\ref{kernel}--\ref{modular} treat algebraic relations.
We do not address the question about
mixed Tate motives at the start of \cite[\S14, Question~1]{Rudge}.

\section{The two parts of an integral}\label{geometry}

An identity between integrals is an identity between numbers.
How can it constrain the geometry of \emph{every} presentation
of those numbers? In a period matrix we can vary the chain of
integration along the rows and the differential form along the
columns. The orbit theorem turns an identity at one matrix into
an identity of functions as the rows of all the matrices move
together. We can then ask which representations must occur to
produce those functions.

We assume familiarity with cohomology of pairs and basic
representation theory of algebraic groups. We explain the roles
of the three cohomology theories in the argument.

\subsection{The orbit input}\label{input}

Let \(W=H^j(U,D)\), where \(U\) is smooth quasi-projective
over \(k\) and \(D\) is empty or a strict normal crossings divisor.
We call this group with its three realizations a \emph{block}.
Betti cohomology pairs with the chains, algebraic de Rham
cohomology supplies classes represented by forms, and dyadic
\'etale cohomology carries the Galois action that will move the rows.
In algebraic de Rham and rational Betti bases put
\[
            M_W:W_{\dR}\otimes_k\C\longrightarrow W_B\otimes_\Q\C
\]
for the comparison matrix. Let \(\cB_d\) be the \(k\)-span of the entries for
\(\dim U\le d\) and arbitrary \(j\). We will use
\begin{equation}\label{B}
       \cB_d=S_d
       =\operatorname{span}_k\{\operatorname{vol}_{d+1}(K):
          K\subset\R^{d+1}\text{ compact semialgebraic}\}.
\end{equation}
Indeed \cite[Proposition~2.1]{DP} gives the equality of the outside
spaces and the inclusion \(S_d\subseteq\cB_d\). Slicing in the
last coordinate gives the remaining inclusion, since the lengths of
the fibers are semialgebraic by cell decomposition. Rudge
\cite[\S1.4]{Rudge} also observes this equality.

Here is the external theorem in the form needed. For a finite sum of
compatibly presented systems \(V\) at a number field point,
identify \(V_{\et}\) with \(V_B\otimes\Q_2\). The identity component
of the Zariski closure of the dyadic Galois image is defined over
\(\Q\) in that marking. Denote the resulting rational group by \(G\).
For every polynomial \(P\) over \(k\), OpenAI
\cite[Theorem~7.3]{OA} gives
\begin{equation}\label{orbit}
      P(M_V)=0\quad\Longrightarrow\quad P(gM_V)=0
                              \quad\text{for every }g\in G(\C).
\end{equation}
Here \(M_V\) is \(c_V^{-1}\) in the notation of that theorem.
The rational structure on \(G\) is part of the input.

For each finite calculation choose a common number field of definition
and an embedding in \(\C\). We may enlarge the field so that the
Galois image lies in the connected group and is Zariski dense there.
Restriction to a subgroup of finite index preserves the connected
closure. All projectors used below have compatible Betti, de Rham
and \'etale realizations. We use the term block also for compatible
systems obtained by sums, tensor products, Tate twists and
compatible subquotients \cite[\S8.1]{OA}.

The starting pairs in that section have smooth boundary.
For normal crossings use the simultaneous suspension of Long and
Le Blanc \cite[\S8.1]{LL}. We recall the maps from
\cite[Lemma~3.1]{DP}. For the \(b\) components \(D_i\) impose
\(u_iv_i=s_i\) over \(U\), where \(s_i\) is the canonical
section of \(\mathcal O(D_i)\), \(u_i\) a scalar and \(v_i\) in that
line bundle. Normal crossings make the total space \(Z\) smooth.
Let \(Z_D\) be the inverse image of \(D\) and let \(Z^\circ\) be the open where
all \(u_i\ne0\). The retractions \(r_i\) setting
\((u_i,v_i)=(1,s_i)\) commute. For \(e=\prod_i(1-r_i^*)\) we have
\[
 eH^{j+b}(Z)\ \longleftarrow\ eH^{j+b}(Z,Z_D)
 \ \longrightarrow\ eH^{j+b}(Z^\circ,Z_D\cap Z^\circ)
 \ \simeq\ H^j(U,D)(-b).
\]
Both arrows are isomorphisms. For the first, the projector kills
cohomology on each intersection over \(D\), where at least one
retraction acts on a contractible pair of axes. For the second,
the relative direct images agree off \(D\) and have zero stalks
along \(D\). Indeed over small coordinate disks centered on \(D\)
scale each vanishing pair by \(t\) and its base coordinate by \(t^2\).
On the restricted open keep \(u_i\) fixed and scale \(v_i\) by
\(t^2\). At \(t=0\) each pair of spaces has contracted into its
boundary. On \(U\times\mathbf G_m^b\)
the projector selects \(H^1\) from each torus. Undoing the twist
gives the original relative block, whose weights we use below.

\subsection{Which varieties are needed?}\label{graph}

For an integral over a domain in \(\R^q\), take the graph of its
real integrand and its Zariski closure over \(k\) in
\(\mathbb A^{q+1}\). We ignore components of dimension less than
\(q\). A graph over a null semialgebraic subset has smaller
dimension, so changing the function there has no effect. Complex
integrals are handled by separating their real and imaginary parts.
For each remaining irreducible component take a smooth projective
model \(X\). Its geometric genus is
\[
         p_g(X)=\dim_k H^0(X,\Omega_X^q)=\dim_k H^q(X,\mathcal O_X).
\]
The equality follows from duality. The number is birationally
invariant, since regular top forms pull back on the domain of a
birational map and extend across codimension two on a smooth
source \cite[Proposition~4.1 and Remark~4.3]{Popa}.
In particular a rational function has \(p_g=0\) for \(q>0\),
since its graph is birational to \(\mathbb P^q\).

\begin{lemma}\label{representation}
An absolutely convergent semialgebraic integral in \(q\) variables
is a \(k\)-linear combination of comparison entries of \(H^q(U,D)\)
with \(U\) open in smooth projective models \(X\) of its graph
components. Both \(X\setminus U\) and the closure of \(D\) can be
taken to be unions of components of one strict normal crossings
divisor on \(X\).
\end{lemma}
\begin{proof}
We track the ambient variety in the proof of \eqref{B}, following
the resolution argument of Huber and M\"uller-Stach
\cite[\S12.2]{HMS} and \cite[Proposition~2.1]{DP}. Discard lower
dimensional cells and separate the open cells on which the function
is continuous. On each graph the integral uses the rational top form
\(y\,dx_1\wedge\cdots\wedge dx_q\), with \(y\) the last coordinate.
Projection is dominant and generically finite on a contributing
component. Off proper algebraic subsets it is \'etale, and we
orient the real sheet by projection. We can discard the exceptional
sets in the base. Components supporting real pieces of full dimension
are defined over \(k_{\R}\), since otherwise the real piece would
lie in the intersection with a distinct conjugate component.

Resolve the projective closure, including the Zariski closure
of the frontier of the integration chain, the sign divisors and
the locus at infinity. Include the exceptional locus and the zero
and pole divisors of the pulled-back form in the resolution.
We work on a dense smooth open where the modification is an
isomorphism. The resulting smooth projective variety is still
birational to the graph component. Near a point of the real
closure of the lifted chain the signs are signs of monomials times
units. The chain off the divisors thus contains a full local orthant
there. In real normal crossings coordinates the form is
\[
          v(x)\prod_i x_i^{e_i}\,dx_1\wedge\cdots\wedge dx_q
\]
with \(v\) a nonvanishing unit, unless the form is zero.
A negative exponent on a divisor through the point would give
infinite absolute integral on that orthant. The compact closure
therefore avoids the poles. Here one resolves over the real
algebraic numbers with strict normal crossings, so that components
through a real point are given by real coordinates.

Delete the pole components to obtain \(U\), and take for \(D\)
the remaining boundary components in \(U\). The form is regular
and restricts to zero on every boundary stratum by dimension.
A compatible semialgebraic triangulation gives an oriented relative
chain, with interior faces cancelling. Integration gives the indicated
comparison entry by Stokes and the comparison for definable simplices
\cite[Proposition~6.1 and Theorem~7.5]{Huber}, applied also on
the smooth intersections. This handles unbounded domains and
integrable singularities in the same construction.
\end{proof}

\subsection{The missing extreme weight}\label{weights}

Fix a place above two. Use the Hodge--Tate convention in which
\(\Q_2(-1)\) has weight one. The weights are the indices of
the nonzero graded pieces of the filtered de Rham realization
with their dimensions, by filtered comparison
\cite[Theorem~3.6]{Bei}. We use their exactness on subquotients
and additivity on tensor products. In particular weights of
endomorphisms are differences. All finite calculations after
extending coefficients to \(\Qb\) take place over a finite
coefficient extension. A \emph{simple constituent} means an
irreducible subquotient over \(\Qb\) for the connected group.

\begin{lemma}\label{weightlemma}
For a block \(W=H^q(U,D)\) of \lem{representation} put
\[
       W_-=\im\big(H^{q-1}(D)\longrightarrow W\big),
       \qquad W_+=W/W_-\ \lhook\joinrel\longrightarrow H^q(U).
\]
The weights of \(W_-\) lie in \([0,q-1]\), those of \(W_+\) in
\([0,q]\). The multiplicity of zero in \(W_+\) is at most \(p_g(X)\).
In particular if \(p_g(X)=0\), the weights of the two pieces lie in
\begin{equation}\label{ranges}
                  [0,q-1]\qquad\text{and}\qquad[1,q]
\end{equation}
respectively. Every simple constituent of \(W_{\et}\) with both
weights \(0\) and \(q\) occurs in \(H^q(X)_{\et}\).
\end{lemma}

\begin{proof}
The alternating complex for \(D\) involves cohomology of smooth
intersections of dimension at most \(q-1\), with no Tate twists.
The weights in any cohomological degree of a smooth \(d\)-fold lie
in \([0,d]\) \cite[Lemma~3.2]{DP}. To see this bound and its
refinement here, use a smooth projective compactification. In the
Gysin spectral sequence for \(H^q(U)\) the contributions from
intersections of codimension \(a\) at infinity are subquotients of
\[
             H^{q-a}\big((X\setminus U)^{[a]}\big)(-a).
\]
The notation denotes the disjoint union of \(a\)-fold intersections,
with \(X\) at \(a=0\). The terms have weights in \([a,q]\),
by filtered comparison on smooth projective varieties of dimension
\(q-a\). Thus only \(H^q(X)\) can supply weight zero, with
multiplicity \(h^q(X,\mathcal O_X)=p_g(X)\). The same reasoning
in arbitrary degree gives the stated dimension bound. Exactness
in the relative sequence proves the assertions. In particular a
simple constituent with weight \(q\) cannot come from \(W_-\),
and one with weight zero in \(W_+\) must come from \(a=0\).
\end{proof}

The distinction between \(W\) and its two pieces is essential.
Even in dimension one, \(\int_1^2 dx/x=\log 2\) comes from
\(H^1(\mathbf G_m,\{1,2\})\), with weights zero and one.
The two endpoints supply weight zero and the punctured
line supplies weight one. There is no simple constituent containing both. Taking
endomorphisms of \(W\) before separating the two pieces would
lose precisely this distinction.

\section{An exact count of top forms}\label{genus}

Suppose we know just one number, the value of a polynomial
in several elliptic periods and \(\pi\). We will see why every
monomial of highest degree matters, and why a factor of \(\pi\)
changes the geometry needed to produce it.

\subsection{Reading a sum of matrix entries}

Simplicity and inequivalence
in the next lemma are for the connected group, so they have to
persist after finite extension of the number field.

\begin{lemma}\label{linear}
Let \(V_1,\ldots,V_m\) be compatible blocks whose dyadic
representations are absolutely simple and pairwise inequivalent
on the joint connected group. Choose one nonzero comparison entry
\(z_i\) of each, allowing algebraic linear combinations of rows
and columns giving a single matrix coefficient.
If \(\sum_i z_i\) is a \(k\)-linear combination of entries of
comparison matrices \(M_{W_j}\), then every \(V_i\) occurs as a
constituent of some \(W_j\) on the joint connected group.
\end{lemma}

\begin{proof}
Take all the blocks together in \eqref{orbit}. Adding \(W_j\)'s
does not shrink the projected connected group on the \(V_i\)'s,
by Zariski density. For a fixed row \(\lambda\) the functions
\(g\mapsto\lambda(gv)\) form a quotient of the representation
as \(v\) varies, for the right translation \(f(g)\mapsto f(gh)\).
For the row of \(z_i\) this map is nonzero at the given column
and hence injective by simplicity.

The resulting simple spaces of functions are in direct sum, since
they are pairwise inequivalent. The translates of the sum generate
that entire direct sum. Indeed the generated submodule projects
nontrivially onto every summand of a multiplicity-free semisimple
module. By \eqref{orbit} the same sum is a sum of coefficient
functions from the \(W_j\)'s, whose translates are a quotient
of a finite sum of copies of these modules. Thus every simple
summand on the left occurs on the right.

Here and below comparison of the two coefficient fields is
algebraic. For example, base change from \(\Qb\) to \(\C\)
along an abstract embedding when comparing modules of the
rational group. Simplicity and inequivalence persist under
algebraically closed extension, and a composition series base
changes to a composition series. This transports the constituent
conclusion back to the dyadic realization. There is no comparison
of topologies on these fields.
\end{proof}

\subsection{Explicit elliptic periods}\label{examples}

For an integer \(a>1\) put
\[
    C_a:\quad y^2=x(1-x)(a-x),\qquad
    \Omega_a=\int_0^1\frac{dx}{\sqrt{x(1-x)(a-x)}} .
\]
We use the smooth projective elliptic curve given by this equation.
In particular \(\Omega_3=\Omega\). To verify \eqref{elliptic}, write
\(A=u^2+(1-u)^2\). Then \(x=u^2/A\) has
\(dx/du=2u(1-u)/A^2\), and the transformed integrand for general \(a\) is
\[
                  \frac{2}{\sqrt{A\big((a-1)u^2+a(1-u)^2\big)}} .
\]
In particular the singularities in the \(x\)-integral are integrable.
For the original coordinate \(x\) the two real arcs between zero
and one form a cycle on \(C_a\). Integrating \(dx/y\) along it
gives \(2\Omega_a\). Therefore \(\Omega_a^q\) is, up to a nonzero
rational factor, a comparison entry of \(\Sym^q H^1(C_a)\).
Use the \(q\)-th tensor powers of the row and column and the
symmetrizing projector over \(\Q\).

We choose one prime for each curve to produce an inertia action
visible on that curve alone. A single common prime, five, will
then move the line fixed by each of those actions.

\begin{lemma}\label{curve}
Let \(p_1,\ldots,p_m\) be distinct odd primes different from five.
Choose integers \(a_i>1\) such that
\begin{equation}\label{crt}
    a_i\equiv3\pmod5,\qquad
    a_i\equiv0\pmod {p_i},\qquad
    a_i\equiv2\pmod {p_j}\quad(j\ne i).
\end{equation}
The joint connected image on the \(H^1(C_{a_i})\) contains
\(\SL_2^m\). For each \(q\ge1\) the blocks \(\Sym^q H^1(C_{a_i})\) satisfy
the hypotheses of \lem{linear}. Each has weights \(0,1,\ldots,q\),
once each.
\end{lemma}

\begin{proof}
Over \(\F_5\) all these curves have four points including infinity.
At \(x=0,1,3\) the right side is zero and at \(2,4\) it is
a nonsquare. The geometric Frobenius polynomial on \(H^1\)
is \(X^2-2X+5\), irreducible over \(\Q_2\) since its discriminant
is \(-16\) and \(-1\) is not a square there.

At \(p_i\) the valuation of
\[
                   j(C_{a_i})=
      \frac{256(a_i^2-a_i+1)^3}{a_i^2(a_i-1)^2}
\]
is negative. After a finite local extension the curve is a Tate
curve \cite[Theorem~1 and Part II]{Tate},
\cite[Theorems~1--2]{Ked}. Inertia at \(p_i\) therefore supplies a nonidentity
unipotent on \(H^1_{\et}\) even after any further finite extension.
Indeed the Tate module, dual to \(H^1_{\et}\),
is obtained from the roots of unity and compatible \(2^r\)-th roots of a Tate parameter of
positive valuation. The roots of unity are unramified, whereas
the denominators of the valuations of the parameter roots are
unbounded. The inertia action is triangular with diagonal one
and cannot have finite image. On every other curve inertia here
is trivial by good reduction, since \(a_j\equiv2\bmod p_i\).

The primes in \eqref{crt} thus distinguish the curves.
For each curve the powers of a nonidentity unipotent are Zariski
dense in a one-parameter unipotent group. Its unique fixed line
is defined over \(\Q_2\). Conjugation by Frobenius at five moves
that line, by irreducibility of the polynomial above. Both groups
lie in the connected closure, which is normal in the full closure.
In a basis of the two lines they are the upper and lower root
groups, generating \(\SL_2\). They act trivially on the other
curves. Thus the connected joint image contains a separate
\(\SL_2\) at every index. The symmetric powers are absolutely
simple, and different factors act nontrivially on different
summands. The weight list follows from weights zero and one on
the curve.
\end{proof}

\subsection{How much geometry must appear in one answer?}

For a finite \(k\)-linear presentation of \(z\in S_q\) by real
semialgebraic integrals, list the \(q\)-dimensional graph components
as in \sect{graph}. Take the sum of their geometric genera,
counting each birational class over \(k\) just once. Lower-dimensional
integrals can be padded with unit intervals. They contribute zero
since the resulting model is birational to a product with a
positive-dimensional projective space. Denote the minimum of these
sums over all presentations by \(g_q(z)\). A rational presentation
gives \(g_q(z)=0\).

Choose the \(a_i\) by \eqref{crt} using the Chinese remainder
theorem, and put \(u_i=\Omega_{a_i}\). To find the minimum
genus for a polynomial in \(\pi,u_1,\ldots,u_m\), keep only
terms of highest degree, discard those containing \(\pi\) and
count what remains. More precisely, for a polynomial
\(P(T,X_1,\ldots,X_m)\) of total degree \(q\), denote by \(P_q\)
its homogeneous part of degree \(q\).

\begin{theorem}\label{many}
Let \(P\in k[T,X_1,\ldots,X_m]\) have degree \(q\ge1\).
Then
\[
 z=P(\pi,u_1,\ldots,u_m)\in S_q\setminus S_{q-1},\qquad
 g_q(z)=\#\{\text{nonzero monomials of }P_q(0,X_1,\ldots,X_m)\}.
\]
In particular \(z\in R_q\) if and only if \(T\) divides \(P_q\).
The minimum rational variable count is then \(q\), and otherwise
\(q+1\).
\end{theorem}

For example take \(p_1=3,p_2=7\) and \(a_1=93,a_2=98\).
The answer depends on whether we add before or after squaring.
\[
       g_2(u_1^2+u_2^2)=2,\qquad
       g_2\big((u_1+u_2)^2\big)=3.
\]
The cross term needs a top form of its own. In degree \(q\)
the corresponding counts are \(2\) and \(q+1\).

\begin{proof}
Products on independent variables and padding give \(z\in S_q\).
The terms of lower degree belong to \(S_{q-1}\). We may subtract
them in either lower bound, since padding them to \(q\) variables
costs zero genus. Consider a remaining monomial
\(c\pi^r\prod_i u_i^{\alpha_i}\) with \(c\ne0\) and
\(r+\sum_i\alpha_i=q\). It is a nonzero matrix coefficient of
\[
        V_{r,\alpha}=\Q(-r)\otimes
                    \bigotimes_i\Sym^{\alpha_i} H^1(C_{a_i}).
\]
Indeed, \(2\pi i\) is the comparison entry of \(\Q(-1)\), and the
algebraic scalars can be put into the row.

On the separate \(\SL_2\)'s of \lem{curve} the Tate line is
trivial, since it is the determinant of an elliptic \(H^1\).
The tensor products are simple on this product group
\cite[Proposition~4.21]{Milne}. The highest weights \(\alpha_i\)
distinguish all the monomials of total degree \(q\), since they
determine \(r\) as well. The extreme Hodge--Tate weights are
\(r\) and \(q\), each of multiplicity one. If \(z\) belonged to
\(S_{q-1}\), then \eqref{B} and \lem{linear} would put each
of these constituents in cohomology of pairs of dimension at
most \(q-1\). Such cohomology has no weight \(q\), by the
dimension bound in the proof of \lem{weightlemma}.

Now take any presentation in \(q\) variables. By
\lem{representation} and \lem{linear}, every \(V_{0,\alpha}\)
that occurs in the sum must occur in a relative block from
that presentation. Since it has both weights \(0\) and \(q\),
\lem{weightlemma} puts it in the projective \(H^q(X)\).
We count these constituents even when several graphs are
birational to one another.

For each birational class take one smooth projective model
dominating all the finitely many models in that class. Resolve
the closure of the graph of the birational identifications,
extending the number field if needed. Pullback on \(H^q\) is
injective since pushforward after pullback is multiplication by
the degree, here one. Thus one copy of the cohomology of this
common model accounts for every distinct simple type detected
in the class. Each of the types above uses one dimension of
weight zero. Exactness bounds their number by the sum of the
\(p_g(X)\)'s, counted once per class.

For the matching upper bound, write each product
\(\prod_i u_i^{\alpha_i}\) with \(r=0\) using \(q\) independent
variables. Its graph closure is dominated by
\(\prod_i C_{a_i}^{\alpha_i}\) via
\[
       ((x_1,y_1),\ldots,(x_q,y_q))
        \longmapsto (x_1,\ldots,x_q,1/(y_1\cdots y_q)).
\]
The positive real sheet is Zariski dense in the image by dimension.
The map is generically finite and separable. Top forms on a smooth
projective model of the image pull back injectively to the product,
extending across indeterminacy in codimension at least two.
The product has just one independent top form by K\"unneth.

If \(r\ge1\), let \(D\) be the product of the cubic radicands in
the \(\sum_i\alpha_i\) integration variables, with empty product
one. Use \eqref{absorb} for the first \(\pi\) and a one-variable
rational integral for each of the other \(r-1\) copies.
The result uses \(q\) variables and has rational integrand.
The identity holds on the open cube, and Tonelli gives absolute
convergence from the finite original product. Hence these terms
cost zero. Together with \eqref{chain} this proves all assertions.
\end{proof}

Taking \(p_1=a_1=3\) and \(P=X_1^q\) proves \thf{square}.
For \(P=\sum_i X_i^q\) the minimum genus is exactly \(m\).
One can also choose an infinite sequence of curves for which the
formula holds on every finite subset. At each stage take a new odd prime
different from five avoiding the previous discriminants.
Choose the new parameter to be zero there, two at the earlier
chosen primes and three at five, in each case modulo the
specified prime. This gives the same proof of \lem{curve}, which
only needs good reduction of the other curves at each chosen prime.

\section{Keeping every rational integral fixed}\label{kernel}

The elliptic examples were deliberately built by multiplication.
For \(q\ge2\) they all belong to \(E_q\), since each \(\Omega_a\)
belongs to \(R_2\). A proof of \thf{infinite} must distinguish
periods even after products, quotients and algebraic extensions.
We will find symmetries which fix an arbitrary finite list of
rational integrals and still move the proposed new periods.

Let \(E_q^0\) be the algebraic closure in \(\C\) of the field
generated over \(k\) by \(\cI\) and all entries of the relative
blocks \(H^q(U,D)\) of \sect{geometry}. Here \(X\) is smooth
and projective with \(\dim X=q\) and \(p_g(X)=0\).
The open subset \(U\subseteq X\) has strict normal crossings
complement, and \(D\) is a possibly empty strict normal crossings
divisor in \(U\). By \lem{representation},
\begin{equation}\label{larger}
                           E_q\subseteq E_q^0 .
\end{equation}
We will prove the field assertions over this larger field. This also
excludes any presentation using only graphs of geometric genus zero,
even if their projections have degree greater than one.

\subsection{The curve coefficients}

We use the following property of iterated integrals from
\cite[Lemma~5.1]{DP}. Any finite list from \(\cI\) is contained
in the field of entries of finitely many compatible blocks \(A\).
After adjoining finitely many ordinary curve blocks \(H^0(C)\)
and \(H^1(C)\), the kernel of the action on those curve blocks acts
unipotently on \(A\), preserving a filtration and acting trivially
on its successive quotients.

Here is the mechanism. With distinct endpoints \(a,b\) an iterated
integral of length \(r\) on \(C\) is a period of \(C^r\) relative
to the union of
\[
                x_1=a,\quad x_1=x_2,\quad\ldots,\quad
                x_{r-1}=x_r,\quad x_r=b .
\]
This is Beilinson's path construction
\cite[\S3.3, Proposition~3.4 and \S3.11]{DG},
\cite[\S3.3]{Odd}. The ordered simplex supplies the relative
chain. The divisors have normal crossings, and each nonempty
intersection is a product of copies of \(C\) or a point.
Thus the filtration from the complex of intersections has
subquotients of tensor constructions on curve cohomology as its
graded terms. The action on each is trivial once the curve action
is trivial. For equal endpoints choose a path to a distinct
algebraic point and append it and its reverse. Concatenation
expresses the original iterated integral as a sum of products of
integrals with distinct endpoints. These filtration assertions pass
to the dyadic Zariski closure by density. No bound on the number
of factors in the tensor products is required.

\subsection{A two-dimensional example}\label{intervals}

Take \(q=2\). Fix the period matrix giving a rational double
integral. Can we still vary the period matrix of a second block?
Suppose its dyadic realization has a two-dimensional subquotient
\(V\) with weights \(0,2\) and full connected projective image
\(\PGL_2\). We will obtain such examples from modular forms of
weight three in \sect{newforms}. We use \(V\) to detect changes
in the second matrix, without requiring a period matrix for \(V\)
itself.

The traceless endomorphisms of \(V\) have weights \(-2,0,2\).
In a graded basis the weights of the matrix positions in
\(\End V\) are
\[
       \begin{pmatrix}0&-2\\2&0\end{pmatrix}.
\]
For the rational integral, \eqref{ranges} gives weights
in \([0,1]\) on \(W_-\) and \([1,2]\) on \(W_+\).
The differences within either interval are at most one in
absolute value. Even \(\End W_-\oplus\End W_+\) therefore
lacks the two extreme weights of the projective action.

What can still change in the first matrix when we fix both
pieces? In a basis starting with \(W_-\) the remaining
infinitesimal changes have the form
\[
                     \begin{pmatrix}0&B\\0&0\end{pmatrix},
                     \qquad B:W_+\longrightarrow W_- .
\]
They commute. They cannot account for the simple nonabelian Lie
algebra \(\slie\) either. Longer filtrations, such as those for
paths, give strictly triangular matrices and the same argument
uses solvability. This is why we first fix the pieces and only
then fix the extensions joining them.

The use of differences of weights goes back to Deligne's
criterion for Hodge structures generated by abelian varieties
\cite[Lemma~5]{Schnell}, applied by Totaro
\cite[Corollary~4.2]{Totaro} to structures with just two
extreme Hodge types. We adapt the arithmetic argument in
\cite[Lemma~5.2 and Proposition~5.3]{DP}. Here the coefficients
may come from the same dimension as the target. We also allow
positive genus and count how many projective actions it can fix.

\subsection{How many projective factors can the inputs determine?}\label{count}

Let \(q\ge2\). Take a finite sum \(T\) of compatible blocks.
In \(T_{\et}\) over \(\Qb\) take two-dimensional subquotients
\(V_1,\ldots,V_m\) with joint connected projective image
\(\PGL_2^m\). Assume the two weights of each \(V_i\) differ
by \(q\) at our chosen place above two.

Let \(W\) be a finite sum of relative blocks \(H^q(U,D)\) as in
\lem{representation}, now of arbitrary genus. Let \(d\) be the
sum of the geometric genera of their projective models, counting
each birational class once. Write \(A,C'\) for finite sums of path
blocks and the corresponding ordinary curve blocks. In the joint
connected group \(G\) of \(T,W,A,C'\) let \(K\) be the kernel
of the action on \(W\oplus A\oplus C'\). Both groups are defined
over \(\Q\). Each surviving projective factor contributes three
independent infinitesimal changes of the target.

\begin{proposition}\label{move}
The image of \(\Lie K\) over \(\Qb\) contains all but at most \(d\)
of the simple factors of the projective Lie algebra.
Put \(B=k(M_W,M_A,M_{C'})\) and \(F=B E_q^0\). Then
\[
                  \trdeg_F F(M_T)\ \ge\ 3\max(0,m-d).
\]
If \(d=0\) and \(T\) itself is a rational rank-two block as above,
the two entries of any one column of \(M_T\) are algebraically
independent over \(F\).
\end{proposition}

\begin{proof}
\emph{Isolating a factor.}
Work over \(\Qb\). By the projective image hypothesis we have a
surjection of Lie algebras
\[
 p=(p_1,\ldots,p_m):\mathfrak h=\Lie G
      \longrightarrow\bigoplus_{i=1}^m\mathfrak s_i,\qquad
 \mathfrak s_i=\mathfrak{sl}(V_i).
\]
The image of any ideal is a sum of some of the simple factors.
For each \(i\) there is a \emph{smallest} ideal
\(\mathfrak a_i\) mapping onto \(\mathfrak s_i\).
Indeed choose one of least dimension. Its bracket with any other
such ideal lies in their intersection and still maps onto
\(\mathfrak s_i\), since \([\mathfrak s_i,\mathfrak s_i]=\mathfrak s_i\).
The bracket must then be the chosen ideal by minimal dimension.
Thus \(\mathfrak a_i\) lies in every such ideal and equals its own
commutator. We will use this minimality again in \sect{onevolume}.

\emph{Finding a constituent.}
Suppose \(p_i(\Lie K)=0\). Then \(\mathfrak a_i\) acts
nontrivially on the inputs. Take a composition series of each
relative block, refining the two pieces of \lem{weightlemma}.
If \(\mathfrak a_i\) killed \(C'\) and every successive quotient
in these series, its action on \(W\) would be strictly triangular.
So would its action on \(A\), by the path filtration. Its image on the
inputs would be solvable. An algebra equal to its commutator
has zero image in a solvable algebra. This contradicts our choice
of \(i\).

Thus \(\mathfrak a_i\) acts nontrivially on some \(U\), either
\(C'\) or a simple constituent of a relative block. The kernel of
\(\mathfrak h\to\End U\) cannot map onto \(\mathfrak s_i\),
since it would then contain \(\mathfrak a_i\). Its image under
\(p_i\) is an ideal and is therefore zero.
It follows that \(p_i\) induces a surjection
\begin{equation}\label{ends}
        \im(\mathfrak h\longrightarrow\End U)
                          \longrightarrow\mathfrak s_i .
\end{equation}
This map is equivariant for conjugation, since both maps from
\(\mathfrak h\) are. The weight comparison is in the endomorphisms
of \emph{one} piece at a time. The quotient has weights
\(-q,0,q\), whereas \(\End C'\) has weights in \([-1,1]\).
Thus \(U\) is a simple constituent of a relative block.
Its own weights lie in \([0,q]\), so a difference of \(q\)
forces both \(0\) and \(q\) to occur.

\emph{One simple type cannot account for two factors.}
This is the additional step for positive genus.
The connected image on \(U\) has a faithful simple representation,
so in characteristic zero \(\End U\) is semisimple as a module
for this image \cite[Theorem~22.42]{Milne}. Hence the subquotient
in \eqref{ends} embeds as a \(G\)-module in \(\End U\).
If the same simple type accounted for distinct \(i,j\), we could
embed both \(\mathfrak s_i\) and \(\mathfrak s_j\) there.
Composition would give a \(G\)-map
\[
            \mathfrak s_i\otimes\mathfrak s_j\longrightarrow\End U,
            \qquad X\otimes Y\longmapsto XY .
\]
The composition map is nonzero. The span of all \(Yu\) is a nonzero \(G\)-invariant
subspace of \(U\), hence all of \(U\), so a nonzero \(X\)
cannot kill it. The source is simple by the full product image
on the two factors \cite[Proposition~4.21]{Milne}. This would
inject a weight \(2q\) into \(\End U\), whose largest possible
weight is \(q\).

Consequently the missing factors require pairwise distinct simple
types with both extreme weights. By \lem{weightlemma} they occur
in the projective \(H^q\)'s. The common model argument of
\thf{many} bounds their number by \(d\). This proves the first
assertion. In particular \(\dim K\ge 3\max(0,m-d)\). The count used
dyadic subquotients, but \(K\) itself is defined on the full
rational blocks and the dimension bound holds over \(\C\).

\emph{From motions to numbers.} Clear denominators in a polynomial
relation over \(B\) on \(M_T\) and apply \eqref{orbit}.
Every \(g\in K(\C)\) leaves those denominators and all coefficients
fixed. The relation consequently holds on
\[
                          \{g_T M_T:g\in K(\C)\}.
\]
The stabilizer is trivial, since \(M_T\) is invertible and \(K\)
already fixes the other blocks. This orbit has dimension
\(\dim K\). The algebraic locus of \(M_T\) over \(B\) has dimension
\(\trdeg_B B(M_T)\), unchanged on extension to \(\C\).
It contains the orbit and gives the required bound over \(B\).

In the rational rank-two case with \(d=0\), the commutator of the image of
\(\Lie K\) is traceless and still surjects onto \(\slie\).
It is therefore \(\slie\). This inclusion transfers to \(\C\)
on the rational two-dimensional space, so the image of \(K_\C\)
contains \(\SL_2\). The orbit of any nonzero column contains every
nonzero vector in \(\C^2\). No nonzero polynomial over \(B\)
can vanish there.

Finally, if the transcendence degree bound failed over the field
of all the indicated generators before algebraic closure,
we would have \(d<m\) and every \(3(m-d)\)-element subset of
the finite list of matrix entries would satisfy a nontrivial
polynomial relation. These finitely many relations would already
use just a finite enlargement of \(W,A,C'\) by genus-zero
blocks and curves, leaving \(d\) unchanged. For a single column
one relation suffices. Passing to an algebraic extension of the
base preserves transcendence degree. This proves the claims
over the compositum \(B E_q^0\).
\end{proof}

\section{Periods from modular forms}\label{modular}

\subsection{Arbitrarily many independent periods}\label{newforms}

We use the source of large projective images in \cite[\S6,
especially Lemma~6.1]{DP}. We recall the details because it is
important to attain the gap \(q\) in exactly \(q\) dimensions.

Fix \(q\ge2\) and set \(w=q+1\). Choose \(m\) distinct sufficiently
large odd primes \(p\). For each take a normalized cuspidal newform
of weight \(w\) and level \(p\) with trivial character if \(w\) is
even. If \(w\) is odd use level \(4p\) with the character induced by
\(\chi_{-4}\). Existence follows from Ross \cite[Theorem~1.2]{Ross}.
For the odd weights the ratio of level to character conductor is
\(p\), avoiding the infinite exceptional family of that theorem.

Scholl \cite[Theorems~1.2.1, 1.2.4 and \S4.2.0]{Scholl}
realizes the two-dimensional factors with coefficients in the Hecke
fields in degree \(q\) of smooth projective varieties of dimension
\(q\). Their Hodge types are \((q,0),(0,q)\) by the holomorphic
and antiholomorphic descriptions of parabolic cohomology.
Their dyadic weights are \(0,q\), by the filtered comparison on
the smooth projective realization. The algebraic projectors are
compatible with comparison. We do not need good reduction at two.

At the selected odd prime \(p\) the conductor exponent is one
by Deligne, Langlands and Carayol \cite[Theorem~A]{Carayol},
\cite[Theorem~12.5.14]{DI}, \cite[\S4, after Theorem~4.2]{Ribet}.
The coefficient prime two is distinct from \(p\). For the
two-dimensional representation \(V\) the Artin conductor gives
\[
      1=\operatorname{codim} V^{I_p}+\operatorname{Swan}_p(V).
\]
Inertia \(I_p\) acts nontrivially, so it fixes a line pointwise.
The determinant is unramified at \(p\) since both the cyclotomic
character and the primitive character are. Thus inertia acts
unipotently.
This also excludes complex multiplication, since in that case
the representation splits over a finite extension
\cite[\S2.4]{Loeffler}. By the open-image theorem in the form
of \cite[Theorems~2.2.2 and 2.3.1]{Loeffler}, the connected
projective image on each chosen dyadic factor is \(\PGL_2\).
Here the adelic result supplies the assertion at the specific
prime two, after extending coefficients to split the quaternion
algebra.

As with the elliptic curves of \sect{examples}, a separate
prime for each form makes the factors independent. At each \(p\)
the other selected factors are unramified.
The powers of a nonidentity unipotent therefore give a one-parameter
subgroup of the joint connected projective image supported on this
factor alone. The intersection with the single factor is normal
in \(\PGL_2\) by surjectivity. Hence it is the entire factor by
simplicity. Doing this for each prime gives the required direct
product, unchanged on finite extension.

\begin{proof}[Proof of \thf{infinite}]
Take for \(T\) the sum of the full rational cohomology groups in
degree \(q\) in these constructions, with copies if needed to
realize coefficient extensions. The dyadic factors just selected
are used only to measure the dimension of a kernel.
By \prf{move} the entries of \(M_T\) have transcendence degree at
least \(3m\) over \(E_q^0\). By \eqref{B} these entries are
algebraic linear combinations of volumes of compact semialgebraic
sets in \(\R^{q+1}\). Since \(m\) is arbitrary, the collection of
those volumes has infinite transcendence degree and contains an
infinite algebraically independent subset. All its members are in
\(S_q\) by slicing. The conclusion over \(E_q\) follows from
\eqref{larger}.
\end{proof}

\subsection{One volume chosen before the inputs}\label{onevolume}

The dimension estimate in \prf{move} leaves a possible loophole.
For each list of input integrals there is a period it cannot
produce, but the period might depend on the list. We now choose
one volume that works against \emph{all} lists of bounded total
genus.

For a finite list of \(q\)-variable semialgebraic integral
presentations, count the geometric genera of the graphs as
in \thf{many}, taking each birational class just once across
the list. Call this their total genus. The input values may
be combined by field operations and by taking roots of
polynomial equations.

\begin{theorem}\label{collective}
For every \(q\ge2\) and \(m\ge1\) there is a positive volume
\(z\) of a compact semialgebraic set in \(\R^{q+1}\) such that
\[
       z\text{ is transcendental over }E_q^0(b_1,\ldots,b_n)
\]
for every finite list of presentations of values \(b_1,\ldots,b_n\)
of total genus less than \(m\).
\end{theorem}

In particular \(z\in S_q\) and \(g_q(z)\ge m\).
The restriction is on the sum over the list. There is no limit
on how many times one may reuse the same graph or on the number
of additional rational integrals. We make no claim of equality
for this construction.

\begin{proof}
\emph{Choose the volume.}
Take the sum \(T_0\) of the modular cohomology groups used for
\thf{infinite} with \(m\) projective factors. By \eqref{B} all
entries of \(M_{T_0}\) are \(k\)-linear combinations of finitely
many positive compact volumes \(v_1,\ldots,v_N\) in \(\R^{q+1}\).
Slice these sets and apply \lem{representation}. Adjoin their
representing blocks to \(T_0\) to obtain \(T\), with
\(v_j=L_j(M_T)\) for \(k\)-linear forms \(L_j\).
These blocks describe the target. No input list has yet been chosen.

Let \(G_T\) be the connected group of \(T\) alone.
For each \(i\) take the smallest ideal of
\(\mathfrak g=\Lie G_T\) over \(\Qb\) mapping onto
\(\mathfrak s_i\), as in \prf{move}.
In that ideal choose \(X_i\) with \(p_i(X_i)\ne0\).
Extend scalars to \(\C\)
as in \lem{linear}. The identities expressing \(M_{T_0}\) in terms
of the volumes hold on the whole orbit by \eqref{orbit}.
Differentiate them at the identity in direction \(X_i\).
Since \(X_i\) acts nontrivially on \(T_0\) and \(M_{T_0}\) is
invertible, at least one \(L_j(X_i M_T)\) is nonzero.

Thus for each \(i\) the polynomial
\(\sum_{j=1}^N t^{j-1}L_j(X_i M_T)\) is nonzero. Choose a positive
integer \(t\) outside the union of these finitely many root sets.
Put
\[
       L=\sum_{j=1}^N t^{j-1}L_j,\qquad
       z=L(M_T)=\sum_{j=1}^N t^{j-1}v_j .
\]
By construction \(L(X_i M_T)\ne0\) for every \(i\).
Disjoint integral translates of the requisite copies of the
compact sets give one compact set of volume \(z\).

\emph{Now choose any proposed inputs.}
If \(z\) were algebraic over the indicated field, it would be
algebraic over a field \(B\) as in \prf{move} with \(d<m\).
Indeed \lem{representation} supplies the blocks for the input
graphs. Algebraicity over \(E_q^0(b_1,\ldots,b_n)\) uses only
finitely many additional generators before algebraic closure,
and these add no genus.

For this joint system project \(\Lie K\) to \(\mathfrak g\).
The image is an ideal because the joint connected group projects
onto \(G_T\). By \prf{move} this ideal maps onto some
\(\mathfrak s_i\), so it contains the previously chosen \(X_i\)
by minimality. On the other hand an equation for \(z\) over \(B\)
holds for \(L(g_T M_T)\) on the whole kernel by \eqref{orbit}
after clearing denominators. The coefficients are fixed. On the
identity component the function is therefore constant, as it
has only finitely many possible values. Its derivative must
vanish on the projected ideal, contradicting \(L(X_i M_T)\ne0\).
\end{proof}

\subsection{Ramanujan's eleven critical values}\label{critical}

\begin{proof}[Proof of \thf{delta}]
In weight twelve at level one Scholl's construction gives a rational
rank-two block \(V\) in degree eleven. Indeed at an auxiliary full
level one takes the invariants under the level group, and the
level-one cusp space is spanned by \(\Delta\)
\cite[\S4.2.0]{Scholl}. There is no complex multiplication since
the conductor of a nontrivial quadratic self-twist would have to
divide one \cite[\S2.2]{Loeffler}. Thus the connected projective
image is \(\PGL_2\) and the weights are \(0,11\).
By \prf{move} the entries of the holomorphic column are algebraically
independent over \(E_{11}^0\).

We recall which values give the two entries, following
\cite[\S7.1]{DP}. Put
\[
    \Lambda_s=(s-1)!(2\pi)^{-s}L(\Delta,s)
         =\int_0^\infty\Delta(iy)y^{s-1}\,dy,\qquad
    A_s=\pi^{11-s}L(\Delta,s).
\]
The Mellin integral is positive and converges at both ends by
modularity. Brown's period polynomial \cite[(6.1)--(6.3)]{Brown}
is
\begin{align*}
 \sum_{s=1}^{11}i^{11-s}\binom{10}{s-1}\Lambda_s Y^{s-1}
      &=\omega_+P_+(Y)+i\omega_-P_-(Y),\\
 P_+(Y)&=\tfrac{36}{691}(Y^{10}-1)+Y^2-3Y^4+3Y^6-Y^8,\\
 P_-(Y)&=4Y-25Y^3+42Y^5-25Y^7+4Y^9.
\end{align*}
In the rational Betti directions of the two parities the column
of \(V\) has entries \((2\pi i)^{11}\omega_+\) and
\((2\pi i)^{11}i\omega_-\), up to nonzero algebraic factors.
The power eleven restores the twist in the polynomial description
\cite[\S6.3]{Brown}, \cite[Definition~1.5]{BH}.
The coefficients of \(Y^{10}\) and \(Y^9\) give
\[
     \Lambda_{11}=\tfrac{36}{691}\omega_+,\qquad
     10\Lambda_{10}=4\omega_- .
\]
Now \(A_s=2^s\pi^{11}\Lambda_s/(s-1)!\).
Every coefficient of the appropriate parity is nonzero.
Thus the \(A_s\) for odd \(s\) are nonzero algebraic multiples
of the first entry, and those for even \(s\) of the second. In particular \(A_{11}\) and \(A_{10}\) are algebraically
independent. Each \(A_s\) belongs to \(S_{11}\) by \eqref{B}.

For an explicit eleven-variable presentation put
\[
 K(t)=\int_0^1\frac{dx}{\sqrt{(1-x^2)(1-tx^2)}} .
\]
The elliptic substitution of Kontsevich and Zagier
\cite[pp.~23--24]{KZ}, with the normalization derived in
\cite[\S7.3, (2)]{DP}, gives
\begin{equation}\label{formula}
 A_s=\frac{2^{s+2}}{(s-1)!}\int_0^1
          t(1-t)K(1-t)^{s-1}K(t)^{11-s}\,dt .
\end{equation}
To see the constant, set \(t=\lambda(iy)\), where \(\lambda\)
is the modular lambda function. Jacobi's identities and Legendre's
relation give
\[
 y=\frac{K(1-t)}{K(t)},\quad
 \Delta(iy)=\frac{t^2(1-t)^2}{256}
         \left(\frac{2K(t)}{\pi}\right)^{12},\quad
 \frac{dy}{dt}=-\frac{\pi}{4t(1-t)K(t)^2}.
\]
Writing \(I_s\) for the integral in \eqref{formula}, reversal
of the limits gives
\[
   \Lambda_s=\frac{2^{12}}{256\cdot4\pi^{11}}I_s
             =\frac{4}{\pi^{11}}I_s .
\]
This proves \eqref{formula}, correcting the missing factor \(1/256\)
in the linked preprint of \cite{KZ} as explained in \cite[\S7.3]{DP}.
There are ten elliptic integrations in addition to \(t\).
Their integrands are nonnegative, so expansion as a multiple
integral is legitimate by Tonelli and the finite Mellin integral.
The subgraph gives a rational integral in twelve variables.
The lower bound follows from transcendence over \(E_{11}^0\)
and \eqref{larger}.

For \(r\ge1\) expand the ten copies of \(K\) and let \(D\) be
the product of their ten polynomial radicands. Identity
\eqref{absorb} converts \(\pi A_s\) into one rational integral on
the twelve-dimensional cube. Each further factor of \(\pi\)
costs one variable. Conversely \(\pi^r A_s\) is, up to algebraic
scale, a nonzero entry of \(V\otimes\Q(-r)\). This simple block
has weights \(r\) and \(11+r\), so \lem{linear} and the dimension
bound of \lem{weightlemma} exclude a semialgebraic presentation
in fewer than \(11+r\) variables.
\end{proof}

There is a distinction even among integrals that use square roots.
For \(\Omega^{11}\) the eleven-variable product comes from
multiplying eleven answers already available in \(R_2\).
For \(L(\Delta,11)\) the extra variable \(t\) in
\eqref{formula} varies the elliptic curve in all ten factors at
once. Even algebraic operations on the entire collection of
rational integrals in eleven variables, together with all the
iterated curve integrals of \sect{field}, cannot produce its value.

\section*{Verification}

From the accompanying \texttt{checks/} directory run
\texttt{python3 -IB verify.py}. The program checks the elliptic
substitutions, point count and sample congruences of \sect{examples}.
For \(a=3,93,98\) it compares two series for
\(\sqrt a\,\Omega_a\) by rational interval arithmetic.
The combined enclosures have width below \(10^{-29}\).
For \(\pi\Omega\) the program also integrates the rational
function obtained from \eqref{absorb} by a geometric series on
the square. The resulting enclosure has width below \(10^{-21}\)
and meets the one from the original area integral.
The program runs the interval calculation of
\cite[\S7.3]{DP} for
all eleven instances of \eqref{formula}, including the period
polynomial normalizations. These checks concern finite identities
and numerical enclosures. The lower bounds use \eqref{orbit}.
OpenAI's \href{https://github.com/openai/math/blob/main/lean/docs/382.md\#scope}{scope statement}
places that general theorem outside the listed Lean Comparator
statements. No formal verification of the present paper is claimed.

An independent AI reviewer checked the mathematics and exposition
of the 12-page draft of 31 December 2026, taking the orbit theorem
as an external input. The same reviewer checked the 16-page
revision, having proposed the extensions of Theorems~\ref{delta}
and~\ref{many} and the positive-genus argument underlying
\prf{move} and \thf{collective}.

\end{document}